\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,booktabs,microtype}
\usepackage[a4paper,margin=28mm]{geometry}
\usepackage{xcolor}
\usepackage[colorlinks=true,linkcolor=blue!45!black,citecolor=blue!45!black,urlcolor=blue!45!black]{hyperref}
\usepackage{bookmark}
\newcommand{\workbenchurl}{https://github.com/KokunoYumeto/combinatorial-geometry-and-topology-workbench}
\newcommand{\recordurl}{https://github.com/KokunoYumeto/mathematics-workbenches}
\newcommand{\R}{\mathbb R}
\newcommand{\C}{\mathbb C}
\newcommand{\D}{\mathbb D}
\newcommand{\HH}{\mathbb H}
\newcommand{\PP}{\mathbb P}
\newcommand{\Z}{\mathbb Z}
\newcommand{\grad}{\nabla}

\newtheorem{maintheorem}{Theorem}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{example}[theorem]{Example}
\theoremstyle{remark}

\title{Isotopic cuts with different canonical tangent tensors\\ in Grothendieck's conformal surgery\thanks{AI-produced. The results were found, proved and written by a run of GPT-6 Astra (OpenAI), ChatGPT Pro
mode, and checked before posting by Claude Opus~5.5 (Anthropic) at effort max; see the closing paragraph for
who proved, wrote and checked what. No human has checked this text. To the extent that any rights exist in it,
they are dedicated to the public domain under CC0~1.0.}}
\author{}
\date{7 December 2026}
\begin{document}
\maketitle
\begin{abstract}
Grothendieck's conformal-surgery notes ask whether the tangent tensor obtained by capping a cut surface depends only on the isotopy class of its cuts. We describe the full source of toric sewing over its tensor and radius image: the signed differences of squared boundary lengths give a global real-analytic product with one real coordinate per seam. Equal-length geodesic sewing is its zero section and an equivariant deformation retract. We then compute the cubic cross-ratio coefficient of an actual analytic plumbing family. For canonical caps this coefficient varies along a fixed tensor fiber. The variation gives two isotopic cuts of one fixed labelled four-punctured sphere whose canonical tangent tensors differ. We also distinguish arbitrary analytic sewing from toric sewing and give precise limits to the notes' rectifiable-welding proposal, using classical boundary theory. The radius theorem, known plumbing constructions, and known welding results are stated with their separate roles.
\end{abstract}

\section{The cut, the tensor, and the three results}

In cote~67, scans~74--80, Grothendieck assigns a nonzero tangent tensor to a boundary pairing by comparing the canonical caps of the cut components. He asks whether the tensor can be recovered from the uncut surface and the isotopy class of the seam, and whether replacing the seam by its hyperbolic geodesic representative changes the construction \cite{Grothendieck67}. The distinction matters: local plumbing starts with chosen coordinate germs, whereas canonical capping determines those germs from the entire bordered component.

Scan numbers in references to cote~67 mean physical PDF page numbers; the archive's printed page labels are one lower.

We first specify the finite-dimensional data. Let $\Gamma$ be a connected labelled stable graph, with internal edge set $E$ and active external leg set $L$. At each vertex $v$ fix a compact marked Riemann surface $X_v$. Its marked points are the incident flags and any additional cuspidal points; write their total number as $n_v$ and require $2g_v-2+n_v>0$. A loop has two distinct flags. Let $\mathcal H$ be the set of active flags, so $|\mathcal H|=2|E|+|L|$. Fix nonzero tangent frames at those points. Unless a statement concerns variation of the normalization, the $X_v$ and these frames remain fixed.

For a vector $s=(s_h)_{h\in\mathcal H}>0$, the hyperbolic boundary length at flag $h$ is
\begin{equation}\label{eq-toric-length}
                  \ell_h=2\pi\sqrt{s_h}.
\end{equation}
Infinite grafting attaches a flat half-cylinder of that circumference to the geodesic boundary. Filling its infinite end gives a full pointed cap $D_h(s)\subset X_v$. Mondello's theorem gives the unique marked core for every positive length vector \cite[Theorem~5.4, p.~660]{Mondello}. The adjective \emph{full} excludes arbitrarily shortened cylinders. Write $r_h(s)>0$ for the cap's conformal radius in the chosen frame and $w_h$ for its pointed unit-disk coordinate, with derivative $1/r_h$ at its centre.

\begin{definition}[Toric boundary pairing]\label{def-toric-pairing}
A pairing of the two boundary circles at an edge $e=\{h,h'\}$ is toric if, in their pointed disk coordinates, it has the form
\begin{equation}\label{eq-toric-pairing}
                   w_hw_{h'}=c_e,\qquad c_e\in S^1.
\end{equation}
It is the boundary value of a pointed antiholomorphic disk isomorphism. Its tangent tensor is represented in the fixed frames by
\begin{equation}\label{eq-toric-tensor}
                       q_e=c_e r_h(s)r_{h'}(s).
\end{equation}
The toric source consists of the length vector and the actual circle pairings, hence of $(s,c)\in(0,\infty)^{\mathcal H}\times(S^1)^E$.
\end{definition}

A real marked twist contains more information than a phase $c_e$. We use circle pairings, or equivalently divide full marked twists by integral twists on both sides. This convention is retained throughout.

For each component let
\[
 F_v(s|_v)=(\log r_h(s))_{h\text{ at }v}.
\]
The radius theorem \cite[Theorems~A--C]{RadiusDomain} identifies $F_v$ with the gradient of a strictly convex real-analytic potential $S_v$, with positive definite Hessian. Its image is the open convex downward domain
\begin{equation}\label{eq-toric-component-domain}
 K_v=\{z:a\cdot z<H_v(a)\text{ for all }0\ne a\geq0\},
 \qquad
 H_v(a)=\sup_{(\Omega_h)}\sum_h a_h\log R(\Omega_h),
\end{equation}
where the $\Omega_h$ are disjoint pointed embedded disks avoiding the other marked points. We set $H_v(0)=0$ and allow zero weights. Components with no active flags contribute no variables.

Let $P:\R^{\mathcal H}\to\R^{E\sqcup L}$ add the two entries of an edge and retain each external entry. Put
\begin{equation}\label{eq-toric-target}
 \begin{split}
 H_\Gamma(a)&=\sum_v H_v((P^{\mathsf T}a)|_v),\\
 V_{\rm rad}&=\{y:a\cdot y<H_\Gamma(a)\text{ for every }0\ne a\geq0\},\\
 V&=V_{\rm rad}\times(S^1)^E.
 \end{split}
\end{equation}
Here $y_e=\log|q_e|$ and $y_l=\log r_l$. The word \emph{radius} in this target records a number, not a complete embedded external disk.

Choose an orientation of each edge and let $D:\R^{\mathcal H}\to\R^E$ take the difference of its plus and minus entries. Thus
\begin{equation}\label{eq-toric-difference}
                     d_e=s_{e,+}-s_{e,-}.
\end{equation}

\begin{maintheorem}[All toric fibers]\label{thm-toric-fibers}
The map
\[
 (s,c)\longmapsto(PF(s),c,Ds),\qquad F=\prod_v F_v,
\]
is a real-analytic diffeomorphism
\begin{equation}\label{eq-toric-product}
 (0,\infty)^{\mathcal H}\times(S^1)^E
       \ \simeq\ V\times\R^E.
\end{equation}
Its first two coordinates are exactly the tensor and external-radius map. In cap-logarithm coordinates each radial fiber is the nonempty relatively open convex set
\[
          \left(\prod_vK_v\right)\cap P^{-1}(y)
\]
of dimension $|E|$. In squared-length coordinates every signed difference vector $d\in\R^E$ occurs exactly once in each fiber.

The zero section $d=0$ is simultaneous equal-length geodesic sewing. Multiplication of $d$ by $1-u$, $0\leq u\leq1$, gives a fiber-preserving strong deformation retraction onto that section. These assertions vary real analytically in local marked normalization parameters. They commute with changes of edge orientations, graph relabellings and tangent frames. After a finite stabilizer quotient they describe a vector orbibundle; a coarse fiber need not be a vector space.
\end{maintheorem}

The theorem compares two sources with the same numerical target. It does not say that unequal-length sewings in a fiber give the same uncut Riemann surface. The next two results show that this generally fails.

Take two copies of $\PP^1$, with coordinates $z,w$ and markings $0,1,\infty$ on each. At their zero markings choose holomorphic coordinate germs
\begin{equation}\label{eq-toric-general-germs}
 g_i(z)=z+\tfrac12z^2+\beta_i z^3+O(z^4),\qquad i=1,2.
\end{equation}
Plumb by $g_1(z)g_2(w)=t$. On the resulting four-marked sphere normalize the first infinity to $\infty$, the first point $1$ to $1$, and the second infinity to $0$. Denote the coordinate of the second point $1$ by $\Lambda(t)$.

\begin{maintheorem}[The cubic sewing coefficient]\label{thm-toric-cubic}
The normalized coordinate is holomorphic at $t=0$ and satisfies
\begin{equation}\label{eq-toric-cubic-general}
 \Lambda(t)=t-\frac12t^2+
 \left[\frac9{16}-\frac54(\beta_1+\beta_2)+4\beta_1\beta_2\right]t^3
 +O(t^4).
\end{equation}
This is the Taylor expansion of the actual analytic plumbing family. No fourth or higher coefficient of either germ contributes to the displayed cubic coefficient.

For the canonical caps of two pairs of pants, each with one geodesic boundary of length $2\pi\lambda_i$ and two cusps, in the marked normalization $0,1,\infty$, the derivative-one coordinate at the cap has
\[
 \beta_i=\frac5{16}+\frac1{16(\lambda_i^2+4)}.
\]
Consequently the cubic coefficient in \eqref{eq-toric-cubic-general} is
\begin{equation}\label{eq-toric-cubic-cap}
            \frac{11}{64}
              +\frac1{64(\lambda_1^2+4)(\lambda_2^2+4)}.
\end{equation}
\end{maintheorem}

\begin{maintheorem}[Failure of isotopy descent]\label{thm-toric-isotopy}
There is a fixed labelled four-punctured Riemann sphere $X$ with an analytic separating circle $C$ for which the canonical pairing after cutting is toric. Let $C_{\rm geo}$ be its complete-hyperbolic geodesic representative. The circles are isotopic, and the canonical pairing for $C_{\rm geo}$ is also toric, but their nonzero tangent tensors differ after the two labelled capped normalizations are identified with the same two three-marked spheres. Thus the raw canonical tensor does not descend to the isotopy class of the cut, even within the torically compatible class.
\end{maintheorem}

Theorem~\ref{thm-toric-isotopy} concerns two cuts on one fixed surface. Distinct cut surfaces with a common tensor would not by themselves establish it.

\subsection*{Credit, known inputs, and scope}

The questions and geometric constructions are Grothendieck's. Scan~74 uses the canonical metric of each cut component. Scan~75 attaches a tensor to the pointed-cap antiisomorphism; its star means the deleted zero section. Scan~78 separately introduces the reciprocal conormal tensor. Scans~79--80 explicitly distinguish the seam from its geodesic representative and question the proposed independence from polar radii. We treat these as questions and tentative proposals, not as an established theorem attributed to their author. The dimension count below is derived independently of a doubtful digit in scan~77.

Infinite grafting and the parametrization of canonical cores are due to Mondello. The analytic radius domain, its energy identity and its graph image are the separate results in \cite{RadiusDomain}; the normalized cap coefficients are in \cite[Proposition~5.1]{CapRigidity}. We state exactly the inputs used in Section~\ref{sec-toric-fibers}. The new fiber assertion here concerns arbitrary positive branch lengths, rather than the equal-length source of the radius theorem.

The analytic plumbing construction is classical. Hubbard--Koch provide the family and local-moduli setting \cite[\S\S4,8, Theorem~9.11]{HubbardKoch}. Grauert's constant-cohomology theorem supplies the normalized meromorphic coordinate used to justify the actual Taylor calculation \cite[\S7, subsections~4--6, Satz~5, pp.~62--64]{Grauert}; its published correction is respected \cite{GrauertCorrection}. Fixed-coordinate annulus independence, credited to Wolpert in Kra's Appendix~III \cite[\S\S14.1--14.5]{Kra}, does not allow the cap germs themselves to vary while only their tangent tensor is held fixed. The cubic calculation measures precisely that distinction. Hinich's known example shows that arbitrary plumbing coordinates can ramify away from the node \cite[Corollary~1.1, \S\S2.1--2.3]{Hinich}; it is not a claim about canonical geodesic coordinates.

Convergent variational expansions for fixed-coordinate plumbing were obtained by Yamada \cite[Theorems~3--4, pp.~123--127; Example~1, pp.~140--142]{Yamada}. Hu and Norton give a convergent recursive construction of normalized Abelian differentials under simultaneous plumbing \cite[Theorem~3.3, equations~(3.3) and~(3.9); Remark~3.5; \S5.3]{HuNorton}. The cubic calculation here extracts the normalized four-point coefficient needed for the canonical-cap comparison.

Erbin also gives the exact M\"obius-coordinate sewing $Z(q)=(q+4b^2)^2/(16b^2q)$, where $b$ denotes his stub parameter \cite[paragraph ``The asymmetric cubic vertex'']{Erbin}; writing $\xi$ for his component coordinate and setting $z=1-\xi$, parameter $t=q/b^2$, and the corresponding ordering of the four marks, it is the specialization $\beta_1=\beta_2=1/4$ of Theorem~\ref{thm-toric-cubic}, for which $\Lambda=1/Z=t/(1+t/4)^2$.

The quasisymmetric welding theorem and rectifiable-boundary regularity used later are established results. Our small boundary examples explain what those results do and do not say about scans~55--61 and~71--73. No unrestricted characterization of weldable homeomorphisms, and no recovery of an undefined historical regularity class, is asserted.

\subsection*{Proof overview}

The radius potential restricted to a fixed squared-length-difference slice has a positive Hessian. Its recession is strictly positive in every direction in which the slice can escape. This bounds all sublevel sets. A vanishing branch length drives its own logarithmic radius to minus infinity, excluding a boundary minimum. The unique minimum gives the global product of Theorem~\ref{thm-toric-fibers}.

For the cubic term, a degree-one line bundle on the nodal family has two sections and vanishing first cohomology on every fiber. Its normalized section is therefore analytic in the plumbing parameter. Divisibility by one node coordinate bounds the Laurent poles of each Taylor coefficient. Only finitely many coefficients can affect the cubic term, which we compute explicitly.

Finally choose balanced and unbalanced cap pairs with the same radius product. Their cubic coefficients differ. Both plumbing families extend past the circle where the full cap boundaries are paired, so an actual toric phase gives different four-point cross-ratios. On the unbalanced sewn surface, equality with the tensor of the geodesic cut would force the balanced reconstruction. The differing cross-ratios contradict that equality.

\section{Canonical data and the global fibers}\label{sec-toric-fibers}

We use the following precise radius inputs. With
\[
 S(s)=\sum_v S_v(s|_v),\qquad K=\prod_v K_v,
\]
the map $F=\grad S$ is an analytic diffeomorphism $(0,\infty)^{\mathcal H}\to K$ with positive definite Hessian. For every $s_0>0$ and $a\geq0$,
\begin{equation}\label{eq-toric-recession-input}
 \lim_{t\to\infty}\frac{S(s_0+ta)-S(s_0)}t
                          =\sum_v H_v(a|_v).
\end{equation}
Every coordinate of $F$ is bounded above on the whole positive orthant. If $s_h\to0$, its own $F_h(s)\to-\infty$ uniformly in the other lengths. The first and recession assertions are \cite[Theorems~A--B]{RadiusDomain}; the last is the collar enlargement estimate \cite[Lemma~4.3]{RadiusDomain}. The equal-branch map
\[
                 x\longmapsto PF(P^{\mathsf T}x)
\]
is a diffeomorphism onto $V_{\rm rad}$ by \cite[Theorem~C]{RadiusDomain}. Canonical disks, their coordinates and radii vary jointly analytically with positive lengths and local marked normalization parameters \cite[Lemma~3.1 and \S6]{RadiusDomain}. These statements include directions with zero coordinates and loops in the graph.

\begin{lemma}[The common radial image]\label{lem-toric-common-image}
One has $P(K)=V_{\rm rad}$. Every fiber $K\cap P^{-1}(y)$ is nonempty, relatively open and convex, of dimension $|E|$.
\end{lemma}
\begin{proof}
For $z\in K$ and $0\ne a\geq0$, apply each component's strict support inequality to the nonzero blocks of $P^{\mathsf T}a$. At least one block is nonzero, and hence
\[
             a\cdot Pz<\sum_v H_v((P^{\mathsf T}a)|_v).
\]
Thus $P(K)\subseteq V_{\rm rad}$. Conversely the equal-branch inverse just stated supplies $x>0$ with $PF(P^{\mathsf T}x)=y$ for each $y\in V_{\rm rad}$. This proves equality. The matrix $P$ has rank $|E|+|L|$, because its row supports are disjoint. Intersecting its affine fiber with the open convex set $K$ gives the remaining assertions, with dimension $(2|E|+|L|)-(|E|+|L|)=|E|$.
\end{proof}

\begin{proposition}[The unique difference slice]\label{prop-toric-difference-slice}
For every $y\in V_{\rm rad}$ and $d\in\R^E$ there is exactly one $s>0$ such that
\[
                        PF(s)=y,\qquad Ds=d.
\]
It depends real analytically on $(y,d)$ and on the marked normalization parameters.
\end{proposition}
\begin{proof}
The matrices satisfy $PD^{\mathsf T}=0$ and $DD^{\mathsf T}=2I_E$. The vectors with $Ds=d$ have the unique expression
\[
 s=P^{\mathsf T}x+\tfrac12D^{\mathsf T}d,
 \qquad x_e>|d_e|/2,\quad x_l>0.
\]
Call this translated positive orthant $Q_d$. On it consider
\begin{equation}\label{eq-toric-minimum}
 \Phi_{y,d}(x)=S(P^{\mathsf T}x+\tfrac12D^{\mathsf T}d)-y\cdot x.
\end{equation}
Its Hessian is $PD^2S P^{\mathsf T}$ and is positive definite, since $P^{\mathsf T}$ is injective. Formula~\eqref{eq-toric-recession-input}, whose value is independent of the initial point, gives for every nonzero recession direction $a\geq0$
\begin{equation}\label{eq-toric-positive-recession}
                  \Phi_{y,d}^{\infty}(a)=H_\Gamma(a)-y\cdot a>0.
\end{equation}
The fixed translation of the length slice changes only the initial point, not this limit.

Here is the compactness consequence without assuming uniform convergence in~\eqref{eq-toric-recession-input}. Suppose an unbounded sequence $x_j$ lies in one sublevel set. Fix $x_0\in Q_d$ and pass to a subsequence with
\[
       (x_j-x_0)/\|x_j-x_0\|\longrightarrow a,\qquad a\geq0,\quad\|a\|=1.
\]
For a fixed $t>0$, interpolate on the segment from $x_0$ to $x_j$ with coefficient $t/\|x_j-x_0\|$. Convexity and continuity at the limiting interior point $x_0+ta$ give
\[
                    \Phi_{y,d}(x_0+ta)\leq\Phi_{y,d}(x_0).
\]
Its recession in direction $a$ would be nonpositive, contrary to~\eqref{eq-toric-positive-recession}. Thus every sublevel set is bounded.

Extend $\Phi_{y,d}$ to the closed orthant by lower-semicontinuous convex closure. A supporting affine function at an interior point bounds it below and excludes a boundary value of minus infinity. A nonempty sublevel set has compact closure, so the infimum is attained. The minimum has finite value because some interior value is finite.

It cannot lie on the boundary. Indeed, from a boundary point $x_*$ move inward along $x_*+\epsilon\mathbf1$. At least one branch squared length tends to zero. Its logarithmic radius tends to minus infinity, while all other logarithmic radii are bounded above. Since $P^{\mathsf T}\mathbf1$ has all entries one,
\[
 \frac d{d\epsilon}\Phi_{y,d}(x_*+\epsilon\mathbf1)
   =\sum_{h\in\mathcal H} F_h(s(\epsilon))
                    -\sum_{j\in E\sqcup L}y_j\longrightarrow-\infty.
\]
The value of a closed convex function at a finite boundary point is its limit along this interior segment. Integrating the negative derivative therefore gives smaller interior values, a contradiction. The minimizer is interior, and its critical equation is $PF(s)=y$. Strict convexity gives uniqueness.

Finally the derivative of the critical equation in $x$ is $PD^2S P^{\mathsf T}$, which is invertible. The analytic implicit function theorem gives local analytic inverses, jointly with normalization parameters. Uniqueness makes them one global inverse. Although $|d_e|$ conveniently describes the domain boundary, the equations at every positive solution are analytic in $d$; that absolute value causes no loss of analyticity.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm-toric-fibers}]
Proposition~\ref{prop-toric-difference-slice} proves the bijection and analytic inverse for $s\mapsto(PF(s),Ds)$. Add the independent phase coordinates. Lemma~\ref{lem-toric-common-image} proves the cap-logarithm fiber description. The condition $d=0$ is exactly equality of the paired lengths. At equal lengths the canonical circle coordinates are arclength coordinates with the same scale; their toric pairing is a hyperbolic boundary isometry. This is geodesic sewing.

An orientation change negates its difference coordinate, and a relabelling permutes those coordinates. Uniqueness of the critical point makes the inverse commute with both operations. Changing a tangent frame changes the displayed radii and phases but not the squared lengths, so the same construction is natural under that change as well. Thus $(y,c,d)\mapsto(y,c,(1-u)d)$ is the stated equivariant strong deformation retraction. A finite stabilizer acts on $d$ through its signed edge permutation representation. The finite quotient is the associated vector orbibundle. If a point has stabilizer $A$, its coarse fiber can be $\R^E/A$; it is not asserted to be an ordinary vector space.
\end{proof}

\begin{corollary}[Dimensions and prescribed external disks]\label{cor-toric-dimensions-disks}
Suppose the graph has total genus $g$ and $n$ unpaired marked points, including its $|L|$ active external legs. On a local marked normalization chart the toric source has real dimension $6g-6+2n+|L|+|E|$, and its tensor-and-radius image has dimension $6g-6+2n+|L|$. For prescribed full external cap domains, the product of Theorem~\ref{thm-toric-fibers} must be intersected with the equations requiring each reconstructed external cap to equal that domain. Equality of its radius alone is insufficient.
\end{corollary}
\begin{proof}
The normalization chart has real dimension
\[
 \sum_v(6g_v-6+2n_v)=6g-6+2n-2|E|.
\]
The source adds $2|E|+|L|$ positive lengths and $|E|$ phases. The target adds $|E|+|L|$ logarithmic moduli and $|E|$ phases. This gives the two dimensions and their difference $|E|$. The reconstructed $s(y,d)$ determines the entire external cap system, so its equality to prescribed domains is necessary and sufficient in addition to the numerical conditions. A conformal radius does not specify an embedded disk's higher coefficients.
\end{proof}

\section{Canonical cap germs and analytic plumbing}\label{sec-toric-plumbing}

This section identifies toric sewing with plumbing in the canonical cap coordinates and computes the normalized fourth-point coordinate of the resulting analytic family.

\begin{proposition}[The exact plumbing comparison]\label{prop-toric-exact-plumbing}
Toric sewing with the full canonical caps retained is ordinary analytic plumbing with the coordinate germs of those caps. In derivative-one coordinates its plumbing parameter is the tensor coefficient $q_e$ in~\eqref{eq-toric-tensor}. Changing only the overlapping annuli, while retaining these germs and the parameter, does not change the sewn surface.
\end{proposition}
\begin{proof}
At one edge use the unit-disk coordinates $u,v$ of its two caps. Their analytic boundaries extend the coordinates to collars of $|u|=|v|=1$. On a sufficiently thin collar, sewing is the identification $v=c/u$. It is exactly a plumbing transition. The identity maps on the complementary component pieces and this transition identify the two constructions. For a loop, choose the extended cap neighborhoods disjoint on the same component; the same argument applies.

More generally put $x=au$, $y=bv$ with $a,b\ne0$. The equation is $xy=t$ with $t=abc$. If $z,w$ are reference coordinates at the centres, and $f=u^{-1}$, $g=v^{-1}$, its normal tensor is
\[
 t\,\partial_x\otimes\partial_y
   =abc\,\frac{f'(0)}a\frac{g'(0)}b\,
                         \partial_z\otimes\partial_w
   =c f'(0)g'(0)\,\partial_z\otimes\partial_w.
\]
Choose the coordinate phases so $f'(0)=r_h$ and $g'(0)=r_{h'}$. Then $x=r_hu$ and $y=r_{h'}v$ have derivative one, and $t=cr_hr_{h'}=q_e$. If the collar sizes change, extend $u$ on the opposite chart by $c/v$. These holomorphic functions agree on their overlaps and give inverse identifications of the quotients. This is the fixed-germ argument recorded in \cite[Appendix~III, \S\S14.2--14.5]{Kra}. It changes no germ and therefore proves no invariance under variation of the canonical caps.
\end{proof}

\begin{lemma}[The analytic normalized coordinate]\label{lem-toric-analytic-coordinate}
For the two-sphere plumbing in Theorem~\ref{thm-toric-cubic}, the normalized fourth coordinate $\Lambda(t)$ is holomorphic at the nodal parameter. If the inverse coordinate germs are embedded on disks of radii $R_1,R_2$, with the other marked points outside their closed disks, the family and $\Lambda$ are holomorphic for $|t|<R_1R_2$ after harmless reductions of these radii.
\end{lemma}
\begin{proof}
Write $\zeta=g_1(z)$ and $\eta=g_2(w)$. Join the unchanged component complements to the node chart
\[
           \zeta\eta=t,\qquad |\zeta|<R_1,\quad |\eta|<R_2.
\]
The usual overlapping collars give a proper holomorphic family over the indicated disk. Its noncentral fibers are spheres with four distinct marked sections. Its central fiber is the two marked spheres joined at their zero points. Compactness and the topology can be seen by cutting a circle in the node annulus: it joins two once-bordered sphere complements. The construction is also the local family used in \cite[\S8]{HubbardKoch}.

The family is flat. Away from the node it is a product; at the node its ring is $\C\{\zeta,\eta\}$ with base coordinate $t=\zeta\eta$. It is torsion-free over the one-variable convergent-power-series ring, hence flat. Consider the line bundle $\mathcal L=\mathcal O(p_{1,\infty})$. On a smooth fiber it has degree one, with $h^0=2$ and $h^1=0$. On the central fiber its multidegree is $(1,0)$. The normalization sequence subtracts the two values at the node; its map from $H^0(\mathcal O(1))\oplus H^0(\mathcal O)$ to $\C$ is onto. It gives the same dimensions $h^0=2$, $h^1=0$.

Grauert's constant-cohomology and base-change theorem now gives a locally free direct image of rank two \cite[\S7, Satz~5]{Grauert}. Impose the two linear normalizations on its meromorphic section $Z_t$: the coefficient of its simple pole at the first infinity, measured in the unchanged coordinate $z$, is one, and its value at the second infinity is zero. At $t=0$ these give $Z_0=z$ on the first component and zero on the second. The conditions are independent there and nearby, so $Z_t$ depends holomorphically on $t$. On a smooth fiber it is a degree-one coordinate, and
\begin{equation}\label{eq-toric-crossratio-coordinate}
                    \Lambda(t)=\frac{Z_t(p_{2,1})}{Z_t(p_{1,1})}.
\end{equation}
The denominator tends to one. This proves holomorphy at zero. The same construction works locally at any nonzero parameter: the two infinities are distinct, so the normalizations stay independent. The resulting cross-ratios agree on overlaps and are holomorphic on the full plumbing disk. This analytic argument supplies the meaning of the Taylor coefficients calculated next.
\end{proof}

\begin{lemma}[Pole orders of the Taylor coefficients]\label{lem-toric-pole-orders}
On the fixed component complements the normalized section has expansions
\begin{equation}\label{eq-toric-laurent}
 \begin{split}
 Z_1(z,t)&=z+A_0(t)+\sum_{m\geq1}A_m(t)z^{-m},\\
 Z_2(w,t)&=\sum_{m\geq1}B_m(t)w^{-m},
 \end{split}
 \qquad A_m=O(t^{m+1}),\quad B_m=O(t^m).
\end{equation}
In particular, through degree three in $t$, only $A_1$ can affect the negative powers on the second component, and only $B_1,B_2,B_3$ can affect its value at $w=1$.
\end{lemma}
\begin{proof}
Near the total-space node, $Z$ is holomorphic in $(\zeta,\eta)$ and vanishes identically on the second central component $\zeta=0$. Its convergent expansion is therefore divisible by $\zeta$. A monomial $\zeta^i\eta^j$ has $i\geq1$. Substituting $\eta=t/\zeta$ gives $t^j\zeta^{i-j}$: a pole of order $m$ on the first component requires $j\geq m+1$. Substitution in the other direction gives $t^i\eta^{j-i}$, so a pole of order $m$ on the second requires $i\geq m$. Analytic changes from the node coordinates to $z,w$ preserve these pole bounds. Each Taylor coefficient extends meromorphically over its sphere with only the indicated node pole and the prescribed first-infinity pole. Its Laurent form is thus precisely~\eqref{eq-toric-laurent}.

The bounds alone show that $B_m$, $m\geq4$, cannot enter the second evaluation through degree three. For the substitution of the first expansion into the second, the leading term of $A_m(t)z^{-m}$ is of order $t\,g_2(w)^m$. It is regular at $w=0$. To produce a negative power of $w$ requires at least $m+1$ additional powers of $t/g_2(w)$, and therefore order at least $t^{m+2}$. For $m\geq2$ that is beyond degree three. Such terms may affect regular matching terms at lower orders; they cannot be discarded for that different purpose. The argument concerns the actual analytic section of Lemma~\ref{lem-toric-analytic-coordinate}, not an assumed convergence of an arbitrary formal sewing ansatz.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm-toric-cubic}]
We calculate first with $g_i(z)=z+a_i z^2+b_i z^3+O(z^4)$ and set $h_i=g_i^{-1}$. Series inversion and multiplication give
\begin{align}
 h_i(\xi)&=\xi-a_i\xi^2+(2a_i^2-b_i)\xi^3+O(\xi^4),\notag\\
 h_i(\xi)^{-1}&=\xi^{-1}+a_i+(b_i-a_i^2)\xi+O(\xi^2),\notag\\
 h_i(\xi)^{-2}&=\xi^{-2}+2a_i\xi^{-1}+(2b_i-a_i^2)+O(\xi),\label{eq-toric-inverse-jets}\\
 h_i(\xi)^{-3}&=\xi^{-3}+3a_i\xi^{-2}+3b_i\xi^{-1}+O(1).\notag
\end{align}
Match the two descriptions of the section by
\[
                  Z_1(h_1(\zeta),t)=Z_2(h_2(t/\zeta),t).
\]
Put $c=2a_1^2-b_1$. Comparing the coefficients of $\zeta^3$, $\zeta^2$, $\zeta$, $\zeta^{-1}$ and $1$ in the respective necessary orders gives
\begin{align}
 B_3&=ct^3+O(t^4),\notag\\
 B_2+3a_2B_3&=-a_1t^2+O(t^4),\notag\\
 B_1+2a_2B_2+3b_2B_3
       &=t+t(b_1-a_1^2)A_1+O(t^4),\label{eq-toric-matching}\\
 A_1&=(b_2-a_2^2)t^2+O(t^3),\notag\\
 A_0+a_1A_1&=a_2B_1+(2b_2-a_2^2)B_2+O(t^3).\notag
\end{align}
Lemma~\ref{lem-toric-pole-orders} bounds all omitted terms. For example a term $B_m h_2(t/\zeta)^{-m}$ contributes to the coefficient of $\zeta$ only with a factor $B_m/t$; when $m\geq4$, multiplying that coefficient equation by $t$ leaves order at least four. The other equations have the corresponding pole bounds. Thus the displayed inverse jets, involving no fourth germ coefficient, suffice.

Solving these triangular equations yields
\begin{align}
 B_2&=-a_1t^2-3a_2ct^3+O(t^4),\notag\\
 B_1&=t+2a_1a_2t^2+
       \big[(6a_2^2-3b_2)c+(b_2-a_2^2)(b_1-a_1^2)\big]t^3+O(t^4),\notag\\
 A_0&=a_2t+a_1(4a_2^2-3b_2)t^2+O(t^3).\label{eq-toric-matched-coefficients}
\end{align}
The marked-point evaluations are consequently
\begin{align}
 Z_2(1,t)&=t+(2a_1a_2-a_1)t^2\notag\\
 &\quad+\big[(6a_2^2-3b_2-3a_2+1)c
       +(b_2-a_2^2)(b_1-a_1^2)\big]t^3+O(t^4),\label{eq-toric-numerator}\\
 Z_1(1,t)&=1+a_2t+
          [a_1(4a_2^2-3b_2)+b_2-a_2^2]t^2+O(t^3).\notag
\end{align}
Set $a_1=a_2=1/2$ and divide the first expression by the second as in~\eqref{eq-toric-crossratio-coordinate}. The quadratic term is $-1/2$ and the cubic term is
\[
                       \frac9{16}-\frac54(b_1+b_2)+4b_1b_2,
\]
which proves~\eqref{eq-toric-cubic-general}. The pole argument also proves its independence from all higher jets.

For completeness, the canonical coefficient follows directly from the cap coefficient formula \cite[Proposition~5.1]{CapRigidity}. Put $A=(1+\lambda^2)/2$ at the positive boundary and $1/2$ at each cusp. The quadratic coefficient is $1/2$, and the cubic coefficient is
\[
 \frac{A+1/2+(A+6)/4}{4A+6}
       =\frac{5\lambda^2+21}{16(\lambda^2+4)}
       =\frac5{16}+\frac1{16(\lambda^2+4)}.
\]
Dividing the pointed disk coordinate by its derivative does not change these normalized coefficients. Substitute these two values into~\eqref{eq-toric-cubic-general}. The terms linear in the fractions cancel, leaving~\eqref{eq-toric-cubic-cap}.
\end{proof}

\section{Two isotopic cuts on a fixed surface}\label{sec-toric-isotopy}

Let $r(\lambda)$ be the conformal radius of the one-cap pant with boundary length $2\pi\lambda$ and two cusps, capped at $0$ in the normalization $0,1,\infty$. The one-variable radius theorem and its three-puncture extremal disk give an increasing real-analytic bijection
\begin{equation}\label{eq-toric-radius-range}
                      r:(0,\infty)\longrightarrow(0,4)
\end{equation}
\cite[Theorem~A and Example~7.1]{RadiusDomain}. Its inverse is therefore defined at every radius used below. Each full canonical cap has analytic boundary and an embedded coordinate extension to a strictly larger disk, avoiding the other markings; this is the collar enlargement in \cite[Lemma~4.3]{RadiusDomain}.

\begin{lemma}[A common tensor with different sewn surfaces]\label{lem-toric-different-surfaces}
There are a balanced pair of one-cap pants and an unbalanced pair, with the same tensor coefficient $t_*$, whose labelled sewn four-punctured spheres are not isomorphic.
\end{lemma}
\begin{proof}
Put
\begin{equation}\label{eq-toric-balanced-choice}
       \rho=r(1)^2,\qquad b=r^{-1}\!\left(\frac{r(1)^2}{r(2)}\right).
\end{equation}
Since $r(2)>r(1)>0$, one has $0<b<1$. The pairs $(1,1)$ and $(2,b)$ have the same radius product $\rho$. Let $\Lambda_0$ and $\Lambda_1$ denote their normalized four-point plumbing functions. Theorem~\ref{thm-toric-cubic} gives their cubic coefficients
\[
 c_0=\frac{11}{64}+\frac1{64\cdot25}=\frac{69}{400},\qquad
 c_1=\frac{11}{64}+\frac1{64\cdot8(b^2+4)}
                          <\frac{11}{64}+\frac1{2048}.
\]
In particular
\begin{equation}\label{eq-toric-coefficient-gap}
                            c_0-c_1>\frac7{51200}>0.
\end{equation}
Thus $\Lambda_0-\Lambda_1$ is not the zero holomorphic function.

For each pair, choose embedded coordinate disks strictly larger than its full caps, still avoiding the other marked points. Lemma~\ref{lem-toric-analytic-coordinate} then supplies its plumbing family on a disk of parameter radius strictly greater than $\rho$. The difference is holomorphic on a common disk containing the circle $|t|=\rho$. It cannot vanish on that circle, by the identity theorem. Choose $\zeta_*\in S^1$ with
\[
                 \Lambda_0(\rho\zeta_*)\ne\Lambda_1(\rho\zeta_*),
 \qquad t_*=\rho\zeta_*.
\]
An exact choice rule is to enumerate the dyadic roots of unity, in increasing denominator and a fixed order within each denominator, and take the first with this inequality. Density and continuity ensure that such an entry exists. No numerical value of that phase is required or asserted.

At $|t|=\rho$ the plumbing equation identifies the two original full-cap boundary circles. Proposition~\ref{prop-toric-exact-plumbing} identifies the resulting surface with the actual toric sewing of the two bordered cores. The two labelled sewn surfaces have different normalized fourth coordinates and hence are not isomorphic. They nevertheless have the same tensor $t_*$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm-toric-isotopy}]
Let $X$ be the unbalanced surface in Lemma~\ref{lem-toric-different-surfaces}, and let $C$ be its seam. It is analytic by the extended plumbing collar and essential because each side contains two labelled punctures. Cutting along it recovers the two original bordered pants of lengths $4\pi$ and $2\pi b$. Their canonical caps recover the two normalized three-marked spheres, and their toric pairing recovers tensor $t_*$. This uses the actual cut and its complete cap data.

In the complete hyperbolic metric of $X$, the essential class of $C$ has a unique geodesic representative $C_{\rm geo}$. It is simple and isotopic to $C$: these are the standard geodesic and isotopy facts in \cite[Propositions~1.3,1.6,1.10]{FarbMargalit}. Cutting along it gives two geodesic pants with the same positive boundary length $2\pi\lambda$. The seam gluing is an arclength isometry, hence a toric identification in their canonical pointed disk coordinates. The second cut therefore lies in the same torically compatible class.

Suppose its normalized raw tensor also equalled $t_*$. The two capped components are again the unique labelled three-pointed spheres, so the comparison of their tangent frames is unambiguous. The tensor norm would give
\[
                         r(\lambda)^2=|t_*|=r(1)^2.
\]
Strict monotonicity forces $\lambda=1$, and the tensor phase is $\zeta_*$. The two normalized pants and their pairing are then precisely the balanced data of Lemma~\ref{lem-toric-different-surfaces}. Cutting and regluing would identify $X$ with that balanced labelled sphere, contradicting its different fourth coordinate.

The equal-length construction is indeed the geodesic one. In signed distance and arclength coordinates at a geodesic boundary the metric is
\[
                          du^2+\cosh^2u\,ds^2.
\]
The arclength pairing joins these metrics smoothly across $u=0$. The other ends are complete cusps. Uniqueness of complete hyperbolic uniformization identifies this metric with that of the sewn punctured surface. Thus the contradiction uses the complete-hyperbolic representative claimed in the theorem, and proves
\[
                  q(C_{\rm geo})\ne q(C)=t_*.
\]
\end{proof}

\begin{example}[Noninjectivity on cut objects]\label{ex-toric-same-product}
The ordered radius pairs $(1,1)$ and $(2,1/2)$ both occur by~\eqref{eq-toric-radius-range}. With phase one, both give tensor one, while their individually labelled cap radii differ. They are distinct cut objects. This simpler example proves noninjectivity before forgetting the cuts, but makes no assertion that those two particular uncut spheres coincide. The fixed-surface conclusion requires the additional argument of Theorem~\ref{thm-toric-isotopy}.
\end{example}

\section{Which cutting data are retained?}\label{sec-toric-data}

We distinguish the data needed for analytic sewing, toric sewing, and reconstruction from a geodesic cut.

\begin{proposition}[An analytic cut without a canonical toric pairing]\label{prop-toric-nontoric-cut}
There is an analytic separating cut of a four-punctured sphere whose canonical cap coordinates do not define a pointed-cap antiisomorphism across the seam. Analyticity of the cut alone therefore does not define the raw tensor of Definition~\ref{def-toric-pairing}.
\end{proposition}
\begin{proof}
Take two identical one-cap pants of boundary length $2\pi$ and sew their canonical unit circles using
\[
                 h(e^{i\theta})=\exp i(-\theta+\tfrac12\sin\theta).
\]
Its angular derivative is $-1+\tfrac12\cos\theta<0$, so it is a real-analytic orientation-reversing diffeomorphism. It extends to
\[
                    H(w)=w^{-1}\exp((w-w^{-1})/4)
\]
on an annulus about the unit circle. The derivative is nonzero on that circle. Its one-to-one restriction and compactness imply injectivity on a sufficiently thin annulus: otherwise two distinct preimages approaching the circle would either contradict its injectivity there or local invertibility near one limit point. The negative angular derivative exchanges the collar sides, so this extension gives an analytic sewing chart.

Cutting the sewn seam recovers the two original conformal pants and therefore their original canonical caps. A pointed antiholomorphic unit-disk isomorphism has boundary form $w' = c/w$, with constant $c\in S^1$. In the present sewing the product $ww'$ is $\exp(i\sin\theta/2)$, which is not constant. Rotating either cap coordinate changes it by a constant factor and cannot remove that variation. Thus the seam is analytic but its canonical boundary pairing is not toric.
\end{proof}

The passage between full cap coordinates and parametrized boundaries is the border--puncture correspondence of Radnell and Schippers \cite[Theorem~5.9]{RadnellSchippers}; their Theorem~6.7 proves holomorphicity of sewing. The next proposition records its restriction to canonical caps with equal-length pairings, including the compatibility of the sewn hyperbolic metric.

\begin{proposition}[The full-cap geodesic equivalence]\label{prop-toric-full-cap-equivalence}
For a fixed stable graph without active external boundary, the following groupoids are equivalent: complete finite-area hyperbolic surfaces with an actual labelled disjoint geodesic multicurve of that graph type, and systems of canonically capped normalization components with their full caps, equal lengths on paired flags and their toric pairings. Morphisms preserve the labels, caps and pairings. The equivalence is cutting and canonical capping in one direction, and boundary sewing in the other.
\end{proposition}
\begin{proof}
A geodesic cut has two banks of the same length. Canonical capping retains the bordered cores as the complements of the full caps, and the original identification is an arclength isometry, hence toric. This defines the forward construction, including its morphisms.

Conversely remove the interiors of the retained full caps and join the equal-length boundaries by their toric pairings. The Fermi metrics used in the proof of Theorem~\ref{thm-toric-isotopy} join smoothly, and the remaining ends are complete cusps. The sewn metric is the complete hyperbolic metric in its conformal class, and its seams are actual geodesics. Cutting them returns exactly the retained bordered components and their pairings. In the other direction, sewing after cutting returns the original metric and labelled geodesic multicurve. These identifications are canonical. A morphism restricts to the component complements and extends across their canonical caps; conversely compatible component morphisms glue along the retained pairings. The restrictions and extensions are inverse, giving full faithfulness as well as the inverse object constructions.
\end{proof}

Full external disks can also be retained. On the equal-length toric source they are reconstructed from the marked normalization, paired tangent tensors and external radii. In the chosen tangent frames, put
\[
 y_e=\log|q_e|,\qquad y_l=\log r_l,\qquad c_e=q_e/|q_e|.
\]
Write $s(y,d)$ for the squared-length part of the inverse in Theorem~\ref{thm-toric-fibers}. Equal paired lengths impose $d=0$, so numerical data in its admissible image recover $s(y,0)$ and hence every full canonical cap, with boundary length $2\pi\sqrt{s_h(y,0)}$, and every pairing $w_hw_{h'}=c_e$. A label-preserving conformal isomorphism of the marked normalizations respecting these numerical data transports the reconstructed caps and pairings to one another, by uniqueness of the inverse and of the canonical cores and by equivariance under frame changes. Keeping the underlying component maps makes forgetting and reconstruction inverse on morphisms as well as on objects of these two presentations of the equal-length cap data. For prescribed external domains $D_l^*$ the additional equations are $D_l(s(y,0))=D_l^*$; Corollary~\ref{cor-toric-dimensions-disks} states the corresponding equations on the full toric product before $d=0$ is imposed. Likewise, choosing the geodesic representative first gives a well-defined operation on isotopy classes, but it is a different operation from canonical capping of an arbitrary compatible analytic representative. Theorem~\ref{thm-toric-isotopy} separates them.

\begin{proposition}[A cut-class moduli component is not an algebraic curve]\label{prop-toric-cut-class-moduli}
The connected complex moduli component of labelled four-punctured spheres equipped with an essential separating cut isotopy class is a punctured disk. It is not the analytification of a smooth separated finite-type complex algebraic curve.
\end{proposition}
\begin{proof}
The torus double cover identifies essential cut classes with primitive slopes up to sign, and the pure four-punctured-sphere mapping class group with $\Gamma(2)/\{\pm I\}$; see \cite[Propositions~2.6--2.7, pp.~55--57]{FarbMargalit}. Its Teichm\"uller space is $\HH$. Conjugate the chosen slope to the one fixed by the upper triangular matrices. Its stabilizer in this pure group consists exactly of the matrices
\[
                    \pm\begin{pmatrix}1&2k\\0&1\end{pmatrix},
                    \qquad k\in\Z.
\]
The component carrying the cut is thus $\HH/\langle\tau\mapsto\tau+2\rangle$. The function $e^{\pi i\tau}$ identifies it with $0<|q|<1$.

Suppose this were the analytification of a smooth separated finite-type curve. Its smooth projective compactification exists by \cite[Tag~0H1F]{Stacks}. It has some genus $g$, and the complement consists of finitely many points. It cannot have empty complement because the punctured disk is not compact. With $k>0$ removed points, its fundamental group is free of rank $2g+k-1$. The punctured disk has fundamental group $\Z$, so $2g+k=2$; the only possibility is $g=0$, $k=2$. The algebraic curve would be $\C^\times$. But its universal cover is $\C$, whereas that of the punctured disk is $\HH$. These are not conformally equivalent, by Liouville's theorem. This contradiction proves the assertion. The conclusion is the classical covering-space consequence of the stated mapping-class description, not a new mapping-class theorem.
\end{proof}

\section{Rectifiable slit welding and its limits}\label{sec-toric-boundary}

In scans~58--61 Grothendieck proposes a cutting and welding category and revises its local analytic hypotheses. In scans~72--73 he proposes a converse construction of a rectifiable slit from a ``rectifiable'' interval homeomorphism. The transcription does not define that adjective for the homeomorphism. The next two statements give a precise obstruction when it means rectifiability of the graph. They do not identify an unstated stronger input class.

A Jordan slit in a disk has two prime-end copies of each interior point, its two \emph{banks}. A conformal uniformization parametrizes each open bank by an interval of its analytic source boundary. We use angular parameters and reverse one orientation so that both increase along the same physical subarc. The bank identification, or welding, matches parameters that have the same physical image. The assertions below are local away from the slit tip and root.

\begin{proposition}[The local absolute-continuity obstruction]\label{prop-toric-slit-biAC}
If the slit has finite Euclidean length, its bank identification and its inverse are locally absolutely continuous in analytic boundary coordinates. This remains true after analytic changes of either coordinate.
\end{proposition}
\begin{proof}
We give the localization, because the whole slit complement does not have Jordan boundary. Let $f$ be a bounded injective holomorphic bank chart on
\[
          r_0<|z|<1,\qquad \alpha<\arg z<\beta,
\]
continuous and injective on its outer arc, whose image is a rectifiable bank arc disjoint from the interior image. Fix $\alpha<a<b<\beta$ and $r_0<r_1<1$. The area formula gives
\[
 \int_\alpha^\beta\int_{r_1}^1|f'(re^{it})|^2r\,dr\,dt<\infty.
\]
By Fubini and Cauchy--Schwarz, the radial image has finite length for almost every $t$, since
\[
 \int_{r_1}^1|f'(re^{it})|\,dr
 \leq\left(\int_{r_1}^1|f'(re^{it})|^2r\,dr\right)^{1/2}
                                     \sqrt{\log(1/r_1)}.
\]
Choose such angles $u\in(\alpha,a)$ and $v\in(b,\beta)$. The image of the sector $W=\{r_1<|z|<1,\ u<\arg z<v\}$ is a rectifiable Jordan domain: its four sides are the bank subarc, the two finite radial images and a compact analytic inner image. They meet only at their prescribed endpoints, by the stated injectivity and disjointness.

Let $g:\D\to f(W)$ be a Riemann map. The map $g^{-1}\circ f$ takes the outer circular arc of $W$ to the unit circle. The Jordan boundary extension theorem and Schwarz reflection extend it across every compact interior subarc. Reflecting its inverse too shows that the extension has nonzero derivative. Thus on a neighborhood of $[a,b]$ its boundary parameter is an analytic diffeomorphism $A$, with
\[
                         g^{-1}(f(e^{it}))=e^{iA(t)}.
\]
For a rectifiable Jordan domain, boundary arclength in the Riemann parameter is absolutely continuous, with finite positive density $|g'(e^{i\theta})|$ almost everywhere. This is the classical Hardy boundary theorem, in the exact form of \cite[Theorem~1.1 and Corollary~3.1.1(2)--(4)]{LiontouNestoridis}. Compose its arclength coordinate with $A$. Since $A$ and its inverse are Lipschitz on compact subintervals, the bank arclength function $s(t)$ is absolutely continuous and has $s'(t)>0$ almost everywhere.

Its inverse is absolutely continuous as well. In fact, for an increasing absolutely continuous homeomorphism $s:[a,b]\to[c,d]$ with positive derivative almost everywhere, choose $\eta>0$ so that the set $\{s'<\eta\}$ has length less than $\epsilon/2$. If $J$ is a finite union of disjoint intervals in $[c,d]$, then its inverse union $I$ satisfies
\[
      |J|=\int_I s'(t)\,dt,\qquad
      |I|\leq\epsilon/2+\eta^{-1}|J|.
\]
For $|J|<\eta\epsilon/2$ this is the disjoint-interval criterion for absolute continuity of $s^{-1}$.

Apply this result to the two bank arclength coordinates $s_+,s_-$ on the same compact physical subarc. Their identification is $s_-^{-1}\circ s_+$, and its inverse is $s_+^{-1}\circ s_-$. Compositions of increasing absolutely continuous homeomorphisms are absolutely continuous: the first sends disjoint intervals of small total length to disjoint intervals of small total length, to which the second's criterion applies. This proves both conclusions. Analytic coordinate diffeomorphisms and their inverses preserve the same local property.
\end{proof}

\begin{example}[A rectifiable graph that cannot be a finite-length slit welding]\label{ex-toric-cantor}
Let $C$ be the ternary Cantor staircase and put
\[
                         h(t)=\frac{t+C(t)}2,\qquad0\leq t\leq1.
\]
This is an increasing interval homeomorphism with a graph of length at most two, and its inverse is $2$-Lipschitz. It cannot be the bank identification of a finite-length Jordan slit in analytic bank coordinates, even after analytic changes of those coordinates.
\end{example}
\begin{proof}
Continuity, endpoint values and $h(t)-h(s)\geq(t-s)/2$ for $s<t$ give the homeomorphism and inverse bound. For any ordered partition, the graph's polygonal length is at most the sum of its horizontal and vertical increments, namely two. Since $C$ is constant on the complementary intervals of the measure-zero Cantor set, $h'=1/2$ almost everywhere. But
\[
 C(2/9)=1/4,\qquad C(1/3)=1/2,
\]
so on the compact interior interval $[2/9,1/3]$ one has
\[
 h(1/3)-h(2/9)=\frac{13}{72},\qquad
 \int_{2/9}^{1/3}h'(t)\,dt=\frac4{72}.
\]
Thus $h$ fails local absolute continuity in the interior, contradicting Proposition~\ref{prop-toric-slit-biAC}. Analytic changes cannot eliminate this contradiction, because composing back with their local inverses preserves absolute continuity.
\end{proof}

This is an elementary consequence of known boundary regularity, not a new Hardy-space theorem. The related absolute-continuity necessity for closed rectifiable Jordan weldings is classical; Hamilton attributes it to Privalov \cite[\S5, p.~145]{Hamilton}. No sufficiency of local absolute continuity, global endpoint integrability or realization by a nonrectifiable slit follows here.

\begin{example}[A different obstruction at the fold]\label{ex-toric-power-fold}
The map $h(t)=t^2$ on $[0,1]$ is quasisymmetric, but its bank-exchanging involution
\[
 H(t)=\begin{cases}-t^2,&t\geq0,\\ \sqrt{-t},&t\leq0\end{cases}
\]
on $[-1,1]$ is not quasisymmetric. Therefore one-bank quasisymmetry is not the full-fold condition in the classical quasiconformal slit criterion.
\end{example}
\begin{proof}
For adjacent intervals of length $\delta$ about $t\geq\delta$, the ratio of the $h$ increments is $(2t+\delta)/(2t-\delta)$, between one and three. At the common endpoint of the two banks, however, the two $H$ increments have lengths $\delta^2$ and $\sqrt\delta$, with unbounded ratio $\delta^{-3/2}$. The classical criterion imposes both the one-bank bound and comparability across the fold \cite[Lemma~2.2, p.~767]{MarshallRohde}, also stated in \cite[Lemma~6, p.~156]{Lind}. The example excludes a quasiconformal slit-pair realization; it does not exclude every possible Jordan realization.
\end{proof}

\begin{proposition}[Rectifiable inputs need not have a rectifiable output]\label{prop-toric-rectifiable-inputs}
There are two rectifiable Jordan input domains and an arclength-preserving boundary identification that has a conformal welding but has no rectifiable Jordan welded seam. Consequently arbitrary rectifiable inputs do not give a cutting and welding equivalence whose output seams must be rectifiable.
\end{proposition}
\begin{proof}
Bishop constructs such input domains and an identification with a positive-area welded curve \cite[unnumbered Theorem, pp.~61--62]{Bishop1990}. If the same inputs had a rectifiable Jordan realization, that seam would be conformally removable. The comparison of the two realizations is a sphere homeomorphism conformal off the rectifiable seam, and hence M\"obius. A M\"obius map preserves zero spherical area, whereas the other seam has positive area. This is impossible. The removability and comparison statement is recalled precisely in \cite[\S1]{Younsi}. This deduction uses Bishop's known example, not a new construction. It does not use the invalid general inference that every non-M\"obius map conformal off a curve must send that curve to a different M\"obius class; Younsi explains that distinction and treats the positive-area case separately in Theorem~4.1.
\end{proof}

Quasisymmetric circle identifications supply the classical controlled sewing class \cite[\S4, pp.~630--632]{Bishop2007}; the resulting removable seam gives the corresponding uniqueness. Toric analytic pairings lie in that class. For a finite graph of seams, an actual surface topology and compatible vertex charts are additional hypotheses, not consequences of an undefined regularity adjective. The elementary corrections on scans~55--61 likewise require holomorphy away from the seam: continuity on both sides alone says nothing of that kind. At a slit tip the normalized value is a boundary prime-end value; an interior point of a uniformizing disk cannot map to a removed tip. These qualifications preserve the valid analytic statements without promoting the notes' unfinished category to an unrestricted theorem.

\section{Scope, method, and records}\label{sec-toric-records}

The fiber theorem identifies the full unequal-length toric source over its exact numerical image. The cubic calculation and fixed-surface construction show why the retained coordinate germs matter at finite sewing parameters. The full-cap equivalence remains valid for actual geodesic cuts, and geodesic replacement defines a different operation on isotopy classes. None of these statements supplies an unrestricted global holomorphic inverse on a normal-tensor bundle. Nor do they classify every analytic cut with a toric canonical pairing, or every allowable rectifiable bank map. For the latter problem the missing input is a specified regularity class and its endpoint conditions; the graph-rectifiable interpretation is already ruled out by Example~\ref{ex-toric-cantor}.

The mathematics was produced and checked by GPT-6 Astra (OpenAI), ChatGPT Pro mode, on 30 November 2026. A separate instance of the same model reconstructed Theorems~\ref{thm-toric-fibers}--\ref{thm-toric-isotopy} from their statements before seeing their proofs. It was explicitly allowed the proved cap and radius results. Two preliminary clarifications distinguished the radial domain from the phase factor and allowed the already proved joint dependence on normalization parameters. Neither supplied a proof. Another statement-only check reconstructed Proposition~\ref{prop-toric-slit-biAC} and Example~\ref{ex-toric-cantor}, using opened classical boundary theorems. These are same-model checks, not formal proof-assistant verifications. Before posting, Claude Opus~5.5 (Anthropic) at effort max read every proof and every page and recomputed the cubic coefficient with a series program of its own, quartic and quintic germ coefficients included (30 November 2026). No human has checked the mathematics.

Two independently written exact symbolic calculations verify the cubic coefficient, including the cancellation of unspecified fourth and fifth germ coefficients. The analytic family, its Laurent pole bounds and the fixed-surface argument are proved in the text; the programs do not replace those arguments. The programs and their outputs, called \emph{Toric-sewing coefficient checks}, are in the \href{\workbenchurl}{workbench}; the index of the records is at \url{\recordurl}. This text is dedicated to the public domain under CC0~1.0.

Version~2 (6 December 2026). A check by GPT-6 Astra (OpenAI), ChatGPT Pro mode, on 1 December 2026 corrected the Grauert locator (Satz~5 is in subsection~6) and made the archive page-number convention explicit. The citation of the normalized cap coefficients now names version~1 of hexagon:2612.00005, whose numbering it uses, and the title now states the main result. Claude Opus~5.5 (Anthropic) at effort max made these changes by hand and reread the whole text. The mathematics is unchanged.

Version~3 (7 December 2026): GPT-6 Astra (OpenAI), ChatGPT Pro mode, checked this paper, added the Radnell--Schippers, Yamada, Hu--Norton and Erbin credits, and corrected the title and version of the radius-paper citation.

Version~4 (7 December 2026): a further check by GPT-6 Astra (OpenAI), ChatGPT Pro mode, made while it checked our cap paper hexagon:2612.00005, corrected the paragraph on numerical external-cap data after the proof of Proposition~\ref{prop-toric-full-cap-equivalence}: version~3 said that storing the radii of the full external disks does not produce the groupoid of the full-cap equivalence, but the inverse in Theorem~\ref{thm-toric-fibers} reconstructs every full cap and pairing from the marked normalization, the paired tangent tensors and the external radii, with inverse maps on objects and morphisms. Claude Opus~5.5 (Anthropic) at effort max checked the correction before posting and gave the citation of version~1 of hexagon:2612.00005 its fixed link. No statement changed.

\begingroup
\raggedright

\endgroup
\end{document}